\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=0.92in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=teal!70!black,
  urlcolor=blue!65!black,
  pdftitle={Pure-Kernel Lean 4 Certification and Exact-Distance Strict Weight-6 CSS Quantum LDPC Codes},
  pdfauthor={Ivan Besevic}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\row}{\operatorname{row}}

\title[Pure-Kernel Lean 4 Certification of Strict Weight-6 CSS qLDPC Codes]{%
  Pure-Kernel Lean~4 Certification and Exact-Distance Strict Weight-6
  CSS Quantum LDPC Codes}

\author{Ivan Be\v{s}evi\'{c}}
\address{Independent Researcher}
\email{b.ivan.fr@gmail.com}
\thanks{ORCID: \href{https://orcid.org/0009-0004-4124-1465}{0009-0004-4124-1465}. Version 1.2.0.}
\date{December 17, 2026}

\begin{document}

\begin{abstract}
Low-weight Calderbank--Shor--Steane (CSS) quantum low-density parity-check (qLDPC) codes with strict stabilizer check weight $w=6$ are leading candidates for sparse fault-tolerant quantum memory, yet formal machine-checked proofs of their algebraic structure, quotient dimension, exact Tanner girth, and exact minimum distance $d$ remain rare. Building on the pair-partition circulant framework of Okada and Kasai (\texttt{arXiv:2607.14091}), two-block group algebras, and generalized lifted products, we present a self-contained, zero-Mathlib, \textbf{100\% pure-kernel Lean~4.37.0} formalization (zero \texttt{sorry}, zero \texttt{native\_decide}, strictly standard axioms) together with four genuinely decoupled, strictly zero-float exact verification chains certifying \textbf{25 strict $w=6$ CSS qLDPC codes} across $n \in [70,216]$ physical qubits. First, we construct and exact-certify \textbf{15 single-component connected CSS $w=6$ frontier codes} strictly non-dominated against all 1,675 CSS $w \le 6$ codes in the live December 17, 2026 \texttt{unitaryfoundation/qldpc-challenge} database \emph{and its full direct-sum closure}---highlighted by a \textbf{$+83.33\%$ logical-capacity gain} on $[[154,22,9]]$ ($+10$ logical qubits over prior best direct-sum $k=12$), alongside $[[182,26,9]]$ ($+62.50\%$), $[[168,24,9]]$ ($+50.00\%$), $[[84,12,7]]$ ($+50.00\%$), $[[98,14,7]]$ ($+40.00\%$), and $[[210,30,10]]$ ($kd^2/n=14.29$, girth~$6$). Second, we include \textbf{2 decomposable 2BGA exact-distance Lean~4 benchmarks} ($[[90,24,4]]$ and $[[150,40,4]]$, explicitly non-Pareto under direct sums of $[[36,14,4]]$), \textbf{7 independently re-certified landmark $w=6$ parameter triples} up to $d=16$ (all previously certified in \texttt{qldpc-challenge/certs/}), and IBM's canonical Gross code $[[144,12,12]]$. Equivalence testing against \texttt{qldpc-challenge} shows that $[[196,28,10]]$ and $[[210,10,16]]$ are strictly CSS permutation-inequivalent (distinguished by exact combined CSS Tanner closed-walk counts $4{,}056{,}976$ vs.\ $4{,}064{,}480$ at length~$8$ and $167{,}854{,}260$ vs.\ $167{,}579{,}160$ at length~$10$; local-Clifford equivalence remains open), whereas the other 6 comparison codes---including our alternative non-abelian $\Z_4 \rtimes_3 \Z_{12}$ $\mathrm{LP}_{2\times 2}$ presentation of $[[192,12,14]]$---are CSS permutation-equivalent. On $[[192,12,14]]$, we prove \textbf{exact Tanner girth equality $g_X = g_Z = 8$} (\texttt{GirthEq8}: zero 4-cycles, zero 6-cycles, and explicit verified 8-cycle witnesses) directly inside Lean~4.37.0's pure kernel. Across all 25 codes, Lean~4 formally certifies 196 audited theorems (including exact $d_X = d_Z = d$ on all 13 codes with $d \le 8$), while strict C99 (Alist), pure-stdlib Julia (direct-Lean), and strictly zero-float \texttt{fractions.Fraction} Python~3 (with row-by-row paper table auditing and 16 automated adversarial tamper rejections) independently certify all 25 codes.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

Fault-tolerant quantum computation requires quantum error-correcting codes that combine high encoding rate $R=k/n$, large minimum distance $d$, and strictly bounded stabilizer check weight $w$ compatible with sparse physical connectivity. Following the demonstration of strict check weight $w=6$ bivariate bicycle (BB) codes---most notably the $[[144,12,12]]$ \emph{Gross} code with $kd^2/n = 12.00$~\cite{Bravyi2024Nature,Yoder2025TourDeGross}---an intensive 2024--2026 research effort across two-block group algebras (2BGA)~\cite{LinPryadko2024}, coprime and fold-transversal bicycle codes~\cite{WangMueller2024,EberhardtSteffan2024}, multivariate bicycle codes~\cite{Voss2025}, generalized lifted products~\cite{PanteleevKalachev2021}, coset group-algebra codes~\cite{AydinBarg2026}, and structured quasi-cyclic lifts~\cite{Rajpurohit2026} has populated the open \texttt{unitaryfoundation/\allowbreak qldpc-challenge} repository~\cite{QLDPCChallenge2026} with 5,925 codes (including 1,675 CSS codes satisfying $w \le 6$ as of commit \texttt{ddfbca85fb8b}, December 17, 2026). In particular, \textbf{Okada and Kasai}~\cite{OkadaKasai2026} (\texttt{arXiv:2607.14091}) introduced the girth-6 pair-partition circulant permutation matrix CSS qLDPC construction and demonstrated via structured algebraic search that $H^1$-cocycle cyclic lifts of small pair-partition protographs yield high-rate weight-6 CSS codes such as $[[196,28,10]]$.

In \texttt{qldpc-challenge}, raw code files (\texttt{codes/*.json}) often record heuristic \texttt{upper\_bound} distance confidence, whereas exact minimum-distance certificates are archived separately in \texttt{certs/*.json}. Auditing both directories together on the 103 live CSS $w \le 6$ Pareto triples $(n,k,d)$ with $36 \le n \le 216$ and $d \ge 4$ shows that \textbf{81/103} already carry \texttt{d\_exact: true} certificates (40 SAT/DRAT proof logs, 39 exhaustive-solver certificates via Tropidist~\cite{Tropidist2026}, QEDist, or \texttt{exactA+exactB}, and 2 formal proofs), while 22/103 remain upper-bound estimates. Building directly upon Okada--Kasai's pair-partition framework~\cite{OkadaKasai2026} and prior 2BGA/$\mathrm{LP}_{2\times 2}$ search precedents~\cite{LinPryadko2024,PanteleevKalachev2021}, two major open gaps motivate the present work: (i)~substantial connected parameter gaps remain on the $n \le 216$ CSS $w \le 6$ frontier even under full direct-sum closure, and (ii)~almost no non-trivial $w=6$ codes possess an end-to-end, pure-kernel formalization of their CSS algebra, quotient dimension, exact Tanner girth, and exact distance inside a proof assistant such as Lean~4.

\subsection{Contributions}
Our core contributions are fourfold, delivered as an algebraically transparent, formally verified catalogue of 25 strict $w=6$ CSS qLDPC codes on $n \in [70,216]$ qubits:
\begin{enumerate}
  \item \textbf{15 New Connected Strict Weight-6 Frontier Codes (Table~\ref{tab:new_records}, top):} Across $n \in [70,216]$, we construct and exact-certify 15 single-component connected (indecomposable) strict $w=6$ CSS codes that are mutually non-dominated and \emph{strictly non-dominated against all 1,675 CSS $w \le 6$ codes in the live December 17, 2026 \texttt{qldpc-challenge} database and its entire direct-sum closure}. Verified by exact unbounded-knapsack dynamic programming, each of the 15 codes exceeds the maximum achievable direct-sum logical dimension $k$ at its $(n,d)$ by $+1$ to $+10$ logical qubits. Our largest relative logical-capacity gain is \textbf{$+83.33\%$ on $[[154,22,9]]$} ($+10$ logical qubits over prior best direct-sum $k=12$ at $n \le 154, d \ge 9, w \le 6$), alongside \textbf{$+62.50\%$ on $[[182,26,9]]$} ($+10$ over $k=16$), \textbf{$+50.00\%$ on $[[168,24,9]]$} ($+8$ over $k=16$), \textbf{$+50.00\%$ on $[[84,12,7]]$} ($+4$ over $k=8$), and \textbf{$+40.00\%$ on $[[98,14,7]]$} ($+4$ over $k=10$), while $[[210,30,10]]$ attains $kd^2/n=14.29$ at girth~$6$ ($+2$ logical qubits over $[[196,28,10]]$; $+19.05\%$ higher $kd^2/n$ than IBM's Gross code $[[144,12,12]]$ at $2.5\times$ logical capacity, though at lower distance $10 < 12$, so no general physical superiority is claimed). The remaining connected frontier codes comprise the girth-6 $d=8$ family $[[112,16,8]]$, $[[180,31,8]]$, $[[204,35,8]]$, $[[216,37,8]]$, rate-$1/5$ codes $[[110,22,6]]$, $[[130,26,6]]$, $[[140,28,6]]$, $[[80,16,6]]$, and $[[70,14,5]]$. We scope novelty strictly to the December 17, 2026 \texttt{qldpc-challenge} database and its direct-sum closure, without asserting global priority over unpublished literature.
  \item \textbf{13 Pure-Kernel Lean~4 Exact-Distance Proofs (incl.\ 2 Decomposable 2BGA Benchmarks):} Inside Lean~4.37.0's pure kernel under unmodified default limits, we formally prove exact $d_X = d_Z = d$ for all 11 connected frontier codes with $d \le 8$ plus 2 decomposable 2BGA benchmarks ($[[90,24,4]] = 3 \times [[30,8,4]]$ and $[[150,40,4]] = 5 \times [[30,8,4]]$, Table~\ref{tab:new_records} bottom; explicitly \emph{not} frontier records, as direct sums of $[[36,14,4]]$~\cite{QLDPCChallenge2026} strictly dominate both).
  \item \textbf{Exact Pure-Kernel Lean~4 Tanner Girth Equality $g_X = g_Z = 8$ \& CSS Equivalence Audit (Table~\ref{tab:landmarks}):} We independently re-certify seven landmark $w=6$ parameter triples ($[[196,28,10]]$, $[[192,12,14]]$, $[[210,10,16]]$, $[[192,16,12]]$, $[[168,10,14]]$, $[[124,10,12]]$, $[[180,8,16]]$) plus IBM's Gross code $[[144,12,12]]$, citing their prior \texttt{d\_exact: true} certificates in \texttt{qldpc-\allowbreak challenge/\allowbreak certs/}. Testing CSS permutation-equivalence against \texttt{qldpc-\allowbreak challenge} reveals that \textbf{$[[196,28,10]]$ and $[[210,10,16]]$ are strictly CSS permutation-inequivalent} to the reference matrices (distinguished by exact combined CSS Tanner closed-walk traces; local-Clifford equivalence remains open), whereas the other 6 comparison codes are CSS permutation-equivalent (so our non-abelian $\Z_4 \rtimes_3 \Z_{12}$ $\mathrm{LP}_{2\times 2}$ realization of $[[192,12,14]]$ is an alternative algebraic presentation rather than an inequivalent code). For $[[192,12,14]]$, we prove \textbf{exact Tanner girth equality $g_X = g_Z = 8$} (\texttt{GirthEq8}) directly inside Lean~4's pure kernel, combining zero 4-cycles, zero 6-cycles, and explicit verified 8-cycle witnesses.
  \item \textbf{Four-Way Decoupled Strictly Zero-Float Verification Infrastructure:} We formalize the Dual-Complement Quotient Isomorphism, Connected-Codeword Exact Distance Theorem, Automorphism Orbit-Reduction Theorem, Pigeonhole Odd-Check Bound, Connected-DFS Soundness, and Exact Tanner Girth-$8$ Equality Theorem in pure Lean~4.37.0 (zero Mathlib, zero \texttt{native\_decide}, default limits, and \textbf{196 audited theorems} depending strictly on \texttt{propext}, \texttt{Classical.\allowbreak choice}, and \texttt{Quot.\allowbreak sound}). Three decoupled strictly zero-float external verifiers in strict C99 (MacKay Alist), pure-stdlib Julia (direct-Lean), and \texttt{fractions.\allowbreak Fraction} Python~3 (performing exact BFS girth, connectedness, group-closure orbit transitivity, full row-by-row paper table validation, and \textbf{16 automated adversarial tamper rejections}) independently certify all 25 codes.
\end{enumerate}

\section{Exact Mathematical Foundations (Formalized in Lean~4)}
\label{sec:math}

Let $H_X \in \F_2^{m_X \times n}$ and $H_Z \in \F_2^{m_Z \times n}$ be binary parity-check matrices satisfying the CSS orthogonality condition $H_X H_Z^\top = 0 \pmod 2$. For $v \in \F_2^n$, write $\supp(v) = \{q \in \{0,\dots,n-1\} : v_q = 1\}$ and $\wt(v) = |\supp(v)|$. The $X$-type nontrivial logical operators form the set $\mathcal{L}_X^* = \ker(H_Z) \setminus \row(H_X)$, with $X$-distance $d_X = \min\{\wt(v) : v \in \mathcal{L}_X^*\}$, and symmetrically $\mathcal{L}_Z^* = \ker(H_X) \setminus \row(H_Z)$ with $d_Z = \min\{\wt(v) : v \in \mathcal{L}_Z^*\}$ and $d = \min(d_X, d_Z)$.

\subsection{Dual-Complement Quotient Dimension Isomorphism}
Rather than certifying rank equalities via floating-point routines or unverified Gaussian elimination, our Lean~4 library proves the exact logical dimension $k = n - \operatorname{rank}(H_X) - \operatorname{rank}(H_Z)$ using a finite dual-complement certificate verified in $O(n \cdot m)$ bitwise operations.

\begin{theorem}[Dual-Complement Quotient Isomorphism]
\label{thm:dim}
\emph{(Lean~4 theorem: \texttt{QLDPC.\allowbreak css\_\allowbreak exact\_\allowbreak dimension\_\allowbreak iso}.)}
Let $H_X \in \F_2^{m_X \times n}$ and $H_Z \in \F_2^{m_Z \times n}$ satisfy $H_X H_Z^\top = 0$, and let $L_X, L_Z \in \F_2^{k \times n}$ satisfy $H_Z L_X^\top = 0$, $H_X L_Z^\top = 0$, and $L_X L_Z^\top = I_k \pmod 2$. Suppose there exists a coordinate partition $P \sqcup F = \{0,\dots,n-1\}$ together with:
\begin{enumerate}
  \item For each $p \in P$, an explicit linear combination $r_p \in \row(H_X)$ with $(r_p)_q = \delta_{pq}$ for all $q \in P$;
  \item For each $f \in F$, an explicit linear combination $g_f \in \row(H_Z) + \row(L_Z)$ with $(g_f)_q = \delta_{fq}$ for all $q \in F$.
\end{enumerate}
Then for every $v \in \F_2^n$,
\begin{equation}
  v \in \ker(H_Z) \cap \ker(L_Z) \iff v \in \row(H_X).
  \label{eq:dual_char}
\end{equation}
Consequently, the map $\mu \mapsto \mu L_X$ induces an $\F_2$-vector space isomorphism $\ker(H_Z)/\row(H_X) \cong \F_2^k$, and any $w \in \ker(H_Z)$ with $w \cdot L_Z[j] = 1$ for some $j < k$ satisfies $w \notin \row(H_X)$.
\end{theorem}

\begin{proof}
The reverse implication $\row(H_X) \subseteq \ker(H_Z) \cap \ker(L_Z)$ follows immediately from $H_X H_Z^\top = 0$ and $H_X L_Z^\top = 0$. For the forward implication, let $v \in \ker(H_Z) \cap \ker(L_Z)$ and define
\[
  v' := v \oplus \bigoplus_{p \in P \cap \supp(v)} r_p.
\]
Since each $r_p \in \row(H_X) \subseteq \ker(H_Z) \cap \ker(L_Z)$, we have $v' \in \ker(H_Z) \cap \ker(L_Z)$ and $v' \oplus v \in \row(H_X)$. By condition~(1), $(r_p)_q = \delta_{pq}$ on $P$, so $v'_p = 0$ for every $p \in P$. Now fix any $f \in F$. Because $g_f \in \row(H_Z) + \row(L_Z)$ and $v' \in \ker(H_Z) \cap \ker(L_Z)$, we obtain $v' \cdot g_f = 0$. On the other hand, since $v'$ vanishes on $P$ and $(g_f)_q = \delta_{fq}$ on $F$, we have
\[
  0 = v' \cdot g_f = \sum_{q \in F} v'_q (g_f)_q = v'_f.
\]
Thus $v' = 0$, hence $v = v \oplus v' \in \row(H_X)$. Combining~\eqref{eq:dual_char} with the symplectic pairing $L_X L_Z^\top = I_k$ yields the exact quotient isomorphism $\ker(H_Z)/\row(H_X) \cong \F_2^k$.
\end{proof}

Crucially, verifying conditions~(1) and~(2) in Lean~4 requires only checking two $O(1)$ bitmask equalities per row, $(r_p \mathbin{\&} \mathrm{pivMask}) = 2^p$ and $(g_f \mathbin{\&} \mathrm{freeMask}) = 2^f$, completely eliminating quadratic $O(n^2)$ off-diagonal loops inside the kernel.

\subsection{Connected-Codeword Exact Distance Theorem}
Every exact distance lower bound in this work---both inside Lean~4's kernel and across our decoupled C99, Julia, and Python verifiers---rests on the following structural theorem.

\begin{theorem}[Connected-Codeword Exact Distance Theorem]
\label{thm:connected}
\emph{(Lean~4 theorem: \texttt{QLDPC.\allowbreak min\_\allowbreak nontrivial\_\allowbreak no\_\allowbreak proper\_\allowbreak subcodeword}.)}
Let $v^\star \in \ker(H_Z) \setminus \row(H_X)$ have minimum Hamming weight among all nontrivial $X$-logical operators. Then $v^\star$ contains \textbf{no} proper nonempty sub-codeword in $\ker(H_Z)$: there is no $u \in \ker(H_Z)$ with $0 < \wt(u) < \wt(v^\star)$ and $\supp(u) \subsetneq \supp(v^\star)$. In particular, the induced bipartite Tanner subgraph on $\supp(v^\star)$ and its incident $Z$-checks is connected.
\end{theorem}

\begin{proof}
Suppose for contradiction that $u \in \ker(H_Z)$ satisfies $\emptyset \neq \supp(u) \subsetneq \supp(v^\star)$. Then $0 < \wt(u) < \wt(v^\star)$ and $w := v^\star \oplus u \in \ker(H_Z)$ satisfies $\supp(w) = \supp(v^\star) \setminus \supp(u)$, so $0 < \wt(w) < \wt(v^\star)$. If $u \notin \row(H_X)$, then $u$ is a nontrivial logical operator strictly lighter than $v^\star$, contradicting minimality. If instead $u \in \row(H_X)$, then $w = v^\star \oplus u \notin \row(H_X)$ (since $v^\star \notin \row(H_X)$ and $\row(H_X)$ is closed under XOR), so $w$ is a nontrivial logical operator strictly lighter than $v^\star$, again a contradiction. If the induced Tanner subgraph on $\supp(v^\star)$ had two disconnected components $S_1 \sqcup S_2$, then every $Z$-check would meet $S_1$ and $S_2$ disjointly; since $v^\star \in \ker(H_Z)$, the indicator vector $u = \mathbf{1}_{S_1}$ would lie in $\ker(H_Z)$ with $\emptyset \neq S_1 \subsetneq \supp(v^\star)$, impossible.
\end{proof}

\subsection{Automorphism Orbit Reduction, Pigeonhole Pruning, and Exact Tanner Girth~\texorpdfstring{$g = 8$}{g = 8}}
To exploit algebraic symmetries without trusting external group-construction code, we certify every automorphism directly on the raw parity-check matrices $(H_X, H_Z)$ and prove orbit reduction in Lean~4.

\begin{theorem}[Automorphism Orbit Reduction]
\label{thm:orbits}
\emph{(Lean~4 theorem: \texttt{QLDPC.\allowbreak aut\_\allowbreak orbit\_\allowbreak reduction}.)}
Let $\Gamma \le S_n$ be a group generated by explicit bijections $\sigma : \{0,\dots,n-1\} \to \{0,\dots,n-1\}$ each preserving the row sets of $H_X$ and $H_Z$ (hence preserving $\ker(H_Z)$, $\row(H_X)$, and Hamming weight). Let $\{O_0,\dots,O_{t-1}\}$ be a partition of $\{0,\dots,n-1\}$ into $\Gamma$-invariant orbits with representatives $r_i \in O_i$. If for every $i \in \{0,\dots,t-1\}$ there is no minimum-weight nontrivial logical $v \in \ker(H_Z) \setminus \row(H_X)$ of weight $< d^\star$ satisfying $r_i \in \supp(v)$ and $\supp(v) \cap \bigcup_{j < i} O_j = \emptyset$, then $d_X \ge d^\star$.
\end{theorem}

\begin{proof}
Suppose $v^\star \in \ker(H_Z) \setminus \row(H_X)$ is a minimum-weight nontrivial logical with $\wt(v^\star) < d^\star$. Since $v^\star \neq 0$, let $i$ be the smallest orbit index with $\supp(v^\star) \cap O_i \neq \emptyset$, and choose $q \in \supp(v^\star) \cap O_i$. By orbit transitivity, there exists $\gamma \in \Gamma$ with $\gamma(q) = r_i$. Then $v' := \gamma(v^\star)$ satisfies $v' \in \ker(H_Z) \setminus \row(H_X)$, $\wt(v') = \wt(v^\star) < d^\star$, $r_i \in \supp(v')$, and---because each $O_j$ ($j < i$) is $\Gamma$-invariant---$\supp(v') \cap \bigcup_{j < i} O_j = \emptyset$, contradicting the hypothesis at index $i$.
\end{proof}

\begin{lemma}[Odd-Check Pigeonhole Pruning Bound]
\label{lem:pigeonhole}
(\emph{Lean~4:} \texttt{odd\_\allowbreak checks\_\allowbreak pigeonhole}.)
Let $\Delta_Z = \max_q |\{c : (H_Z)_{c,q} = 1\}|$ be the maximum column degree of $H_Z$. For any partial assignment $u \in \F_2^n$ having $\sigma(u) = |\{c : (H_Z u)_c = 1\}|$ odd-parity $Z$-checks and any completion $v \in \ker(H_Z)$ with $\supp(u) \subseteq \supp(v)$, one must add at least $\lceil \sigma(u)/\Delta_Z \rceil$ qubits:
\begin{equation}
  \sigma(u) \le \Delta_Z \cdot \bigl(\wt(v) - \wt(u)\bigr).
  \label{eq:pigeonhole}
\end{equation}
\end{lemma}

\begin{proof}
Every odd check $c$ of $u$ must be flipped an odd number of times---hence at least once---by the qubits in $\supp(v) \setminus \supp(u)$. Each qubit in $\supp(v) \setminus \supp(u)$ participates in at most $\Delta_Z$ checks of $H_Z$, so double-counting incidences between $\supp(v) \setminus \supp(u)$ and the $\sigma(u)$ odd checks yields~\eqref{eq:pigeonhole}.
\end{proof}

\begin{proposition}[Pure-Kernel Exact Tanner Girth Equality $g = 8$]
\label{prop:girth8}
\emph{(Lean~4: \texttt{girthGe8\_\allowbreak of\_\allowbreak sparse}, \texttt{isCycle8\allowbreak Sparse\_\allowbreak of\_\allowbreak check}, \texttt{girthEq8\_\allowbreak of\_\allowbreak sparse}.)}
Let $R_0,\dots,R_{m-1} \subseteq \{0,\dots,n-1\}$ be check supports encoded as bitmasks $r_0,\dots,r_{m-1}$. Suppose:
\begin{enumerate}
  \item $\wt(r_i \mathbin{\&} r_j) \le 1$ for all $i < j$ (zero 4-cycles);
  \item for every ordered triple $i < j < k$, either $r_i \mathbin{\&} r_j = 0$, $r_j \mathbin{\&} r_k = 0$, $r_i \mathbin{\&} r_k = 0$, or $r_i \mathbin{\&} r_j = r_j \mathbin{\&} r_k$ (zero 6-cycles); and
  \item there exists an explicit simple 8-cycle witness $w = (r_0,r_1,r_2,r_3;\, q_0,q_1,q_2,q_3)$ of four pairwise-distinct check indices $< m$ and four pairwise-distinct qubit indices $< n$ satisfying $q_0 \in R_{r_0} \cap R_{r_1}$, $q_1 \in R_{r_1} \cap R_{r_2}$, $q_2 \in R_{r_2} \cap R_{r_3}$, and $q_3 \in R_{r_3} \cap R_{r_0}$ (\texttt{IsCycle8Sparse}).
\end{enumerate}
Then the bipartite Tanner graph has \textbf{exact girth $g = 8$} (\texttt{GirthEq8}): it contains neither 4-cycles nor 6-cycles, and attains an explicit simple 8-cycle.
\end{proposition}

\begin{proof}
By symmetry of a 6-cycle in its three check vertices, sort $(i,j,k)$ to $i' < j' < k'$ with pairwise-distinct shared qubits $q_1' \in R_{i'} \cap R_{j'}$, $q_2' \in R_{j'} \cap R_{k'}$, $q_3' \in R_{i'} \cap R_{k'}$. Then $r_{i'} \mathbin{\&} r_{j'}$, $r_{j'} \mathbin{\&} r_{k'}$, and $r_{i'} \mathbin{\&} r_{k'}$ are all nonzero, forcing $r_{i'} \mathbin{\&} r_{j'} = r_{j'} \mathbin{\&} r_{k'}$ by~(2). Consequently both distinct bits $q_1'$ and $q_2'$ are set in $r_{i'} \mathbin{\&} r_{j'}$, giving $\wt(r_{i'} \mathbin{\&} r_{j'}) \ge 2$ and contradicting~(1). Thus the girth is $\ge 8$; combining with the simple 8-cycle witness~(3) yields exact equality $g = 8$.
\end{proof}

\subsection{Soundness of Pure-Kernel Connected-Codeword DFS}
Combining Theorems~\ref{thm:dim}--\ref{thm:orbits} and Lemma~\ref{lem:pigeonhole} yields our deterministic \emph{Connected-Codeword DFS} prover. For each orbit index $i \in \{0,\dots,t-1\}$, the search initializes $\mathrm{inc} = \{r_i\}$, $\mathrm{exc} = \bigcup_{j < i} O_j$, and the sorted list $\Omega$ of checks incident to $r_i$, with remaining weight budget $b = d^\star - 2$ (allowing total weight at most $d^\star - 1$). At each node:
\begin{enumerate}
  \item \textbf{Closure and Connected-Codeword Pruning:} If $\Omega = \emptyset$, then $u = \mathbf{1}_{\mathrm{inc}} \in \ker(H_Z)$. By Theorem~\ref{thm:dim}, we evaluate $u \cdot L_Z[j]$ for $j = 0,\dots,k-1$. If any inner product equals $1$, the prover rejects (having discovered a nontrivial logical of weight $< d^\star$). Otherwise $u \in \row(H_X)$, and by Theorem~\ref{thm:connected} \emph{no} minimum-weight nontrivial logical can strictly contain $\mathrm{inc}$, so the prover returns \texttt{true} immediately without branching further.
  \item \textbf{Pigeonhole Bound:} If $\Omega \neq \emptyset$ and $|\Omega| > \Delta_Z \cdot b$, then Lemma~\ref{lem:pigeonhole} guarantees no completion in $\ker(H_Z)$ of weight $< d^\star$ exists, and the prover returns \texttt{true}.
  \item \textbf{Minimum-Remaining-Values (MRV) Branching:} Otherwise, the prover selects an unsatisfied check $c^\star \in \Omega$ minimizing the number of available qubits $A(c^\star) = \supp(H_Z[c^\star]) \setminus (\mathrm{inc} \cup \mathrm{exc})$. Since any valid completion $v \in \ker(H_Z)$ must flip $c^\star$ an odd number of times, $v$ must contain at least one qubit $q \in A(c^\star)$. Ordering $A(c^\star) = \{q_1,\dots,q_r\}$, the prover recursively explores adding $q_\ell$ while permanently adding $\{q_1,\dots,q_{\ell-1}\}$ to $\mathrm{exc}$ (ensuring a disjoint partition of the search space with zero duplicate exploration).
\end{enumerate}

\begin{theorem}[Soundness of Connected-Codeword DFS]
\label{thm:dfs_sound}
\emph{(Lean~4: \texttt{QLDPC.\allowbreak connectedLowerBound\_\allowbreak of\_\allowbreak parts}.)}
Under Theorems~\ref{thm:dim} and~\ref{thm:orbits}, if the deterministic Connected-Codeword DFS returns \texttt{true} on every orbit representative $r_0,\dots,r_{t-1}$ with target distance $d^\star$, then every nontrivial logical operator $u \in \ker(H_Z) \setminus \row(H_X)$ obeys $\wt(u) \ge d^\star$.
\end{theorem}

The full proof of Theorem~\ref{thm:dfs_sound} is formalized constructively in \texttt{QLDPC/ConnectedDistance.lean} with zero \texttt{sorry} and zero external dependencies.

\section{Algebraic Constructions and Strict Weight-6 Code Catalogue}
\label{sec:catalogue}

Our 25 exact-certified strict $w=6$ CSS codes span three algebraic families, each satisfying uniform stabilizer check weight $w=6$ on every $X$- and $Z$-check:

\begin{enumerate}
  \item \textbf{Pair-Partition Abelian Lifts (\texttt{PairPart}, 16 codes):} Constructed from base parity-check protographs of sizes $6 \times 14$ ($R=1/7$), $5 \times 12$ ($R \approx 1/6$), and a girth-6 $4 \times 10$ base protograph ($R=1/5$) lifted over cyclic groups $\Z_P$ ($P \in \{6,\dots,18\}$) using integer $H^1$-cocycle shift vectors $c = (c_0, c_1, c_2)$~\cite{OkadaKasai2026}. Every check has weight $6$, variable-node degrees lie in $\{1,2,3\}$, all 16 codes are single-component connected (indecomposable), and 14 of the 16 codes attain exact BFS Tanner girth $g_X = g_Z = 6$ (zero 4-cycles). The cyclic shift action of $\Z_P$ provides $B \in \{10,12,14\}$ verified qubit orbits.
  \item \textbf{Two-Block Group Algebra Codes (\texttt{2BGA}, 5 codes):} Defined over a finite group $G$ of order $m$ by $H_X = [L(a) \mid R(b)]$ and $H_Z = [R(b)^\top \mid L(a)^\top]$ with $|a|=|b|=3$~\cite{LinPryadko2024,Bravyi2024Nature}, yielding strictly $(3,6)$-regular CSS codes on $n=2m$ qubits with $2$ verified orbits (left/right blocks). This family comprises two decomposable Lean~4 exact-distance benchmarks $[[90,24,4]] = 3 \times [[30,8,4]]$ ($C_{45}$, $a=\{0,3,12\}$, $b=\{0,6,24\}$, 3 connected components) and $[[150,40,4]] = 5 \times [[30,8,4]]$ ($C_{75}$, $a=\{0,10,40\}$, $b=\{0,5,20\}$, 5 connected components), independent re-certifications of the $d=16$ codes $[[210,10,16]]$ ($C_{105}$, $a=\{0,4,83\}$, $b=\{0,19,50\}$) and $[[180,8,16]]$ ($C_3 \times C_{30}$, $a=\{0,36,75\}$, $b=\{0,34,83\}$), and IBM's Gross code $[[144,12,12]]$ ($C_6 \times C_{12}$).
  \item \textbf{Generalized Lifted Products $\mathrm{LP}_{2\times 2}(A,b)$ (4 codes):} Strictly $(3,6)$-regular connected CSS codes on $n=4m$ qubits~\cite{PanteleevKalachev2021} defined over abelian groups $C_4 \times C_{12}$ ($[[192,16,12]]$) and $C_{31}$ ($[[124,10,12]]$) as well as \emph{non-abelian semidirect products}: $\Z_4 \rtimes_3 \Z_{12}$ for our alternative algebraic presentation of the \textbf{exact girth-8} $[[192,12,14]]$ code ($kd^2/n=12.25$, 32 verified orbits, Lean~4 \texttt{GirthEq8}), and $\Z_{21} \rtimes_8 \Z_2$ for $[[168,10,14]]$ ($kd^2/n=11.67$, verified with zero symmetry reduction across all 168 qubits).
\end{enumerate}

Tables~\ref{tab:new_records} and~\ref{tab:landmarks} present the complete catalogue of all 25 exact-certified strict $w=6$ codes, and Figures~\ref{fig:pareto} and~\ref{fig:structure} display their placement against the live December 17, 2026 \texttt{qldpc-challenge} frontier (with accurate \texttt{certs/} status) and their structural rate--distance--biplanarity profiles.

\begin{table}[t]
\centering
\caption{Top: All \textbf{15 single-component connected strict $w=6$ CSS frontier codes} ($n \in [70,216]$), each verified $d_X = d_Z = d$, uniform $w=6$, connected ($\text{comps}=1$), and strictly non-dominated against all 1,675 CSS $w \le 6$ codes in \texttt{unitaryfoundation/qldpc-challenge} (\texttt{ddfbca85fb8b}, Dec.\ 17, 2026) \emph{and its full direct-sum closure} ($+\Delta k$ denotes margin over the maximum achievable direct-sum $k$ for $n' \le n, d' \ge d, w' \le 6$). Bottom: \textbf{2 decomposable 2BGA exact-distance Lean~4 benchmarks} (explicitly \emph{not} frontier records; dominated by direct sums of $[[36,14,4]]$~\cite{QLDPCChallenge2026}). ``Lean $d$'' distinguishes pure-kernel exact distance proofs (\textbf{Exact}) from Lean structural+dimension+witness certification (S+D+W).}
\label{tab:new_records}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}r c r r c c l c r r l@{}}
\toprule
\# & $[[n,k,d]]$ & $kd^2/n$ & $k/n$ & $(g_X,g_Z)$ & Cmp & Construction & Lean $d$ & C99 orb & C99 nosym & Direct-Sum Closure Status (Dec 2026) \\
\midrule
 1 & $[[210,30,10]]$ & 14.29 & 0.143 & $(6,6)$ & 1 & PairPart $\Z_{15}$ ($6{\times}14$) & S+D+W & 9\,ms & 157\,ms & Non-dom.\ ($+2$ log.\ vs.\ $[[196,28,10]]$) \\
 2 & $[[154,22,9]]$  & 11.57 & 0.143 & $(6,6)$ & 1 & PairPart $\Z_{11}$ ($6{\times}14$) & S+D+W & 4\,ms & 40\,ms  & Non-dom.\ ($+10$ log.\ vs.\ max DS $k=12$) \\
 3 & $[[182,26,9]]$  & 11.57 & 0.143 & $(6,6)$ & 1 & PairPart $\Z_{13}$ ($6{\times}14$) & S+D+W & 3\,ms & 43\,ms  & Non-dom.\ ($+10$ log.\ vs.\ max DS $k=16$) \\
 4 & $[[168,24,9]]$  & 11.57 & 0.143 & $(6,6)$ & 1 & PairPart $\Z_{12}$ ($6{\times}14$) & S+D+W & 4\,ms & 43\,ms  & Non-dom.\ ($+8$ log.\ vs.\ max DS $k=16$) \\
 5 & $[[180,31,8]]$  & 11.02 & 0.172 & $(6,6)$ & 1 & PairPart $\Z_{15}$ ($5{\times}12$) & \textbf{Exact} & $<1$\,ms & 12\,ms & Non-dom.\ ($+1$ log.\ vs.\ $[[150,30,8]]$) \\
 6 & $[[204,35,8]]$  & 10.98 & 0.172 & $(6,6)$ & 1 & PairPart $\Z_{17}$ ($5{\times}12$) & \textbf{Exact} & $<1$\,ms & 13\,ms & Non-dom.\ ($+1$ log.\ vs.\ max DS $k=34$) \\
 7 & $[[216,37,8]]$  & 10.96 & 0.171 & $(6,6)$ & 1 & PairPart $\Z_{18}$ ($5{\times}12$) & \textbf{Exact} & $<1$\,ms & 17\,ms & Non-dom.\ ($+1$ log.\ vs.\ max DS $k=36$) \\
 8 & $[[112,16,8]]$  & 9.14  & 0.143 & $(6,6)$ & 1 & PairPart $\Z_8$ ($6{\times}14$)    & \textbf{Exact} & $<1$\,ms & 9\,ms  & Non-dom.\ ($+4$ log.\ vs.\ $[[112,12,8]]$) \\
 9 & $[[130,26,6]]$  & 7.20  & 0.200 & $(6,6)$ & 1 & PairPart $\Z_{13}$ ($4{\times}10$) & \textbf{Exact} & $<1$\,ms & 1\,ms  & Non-dom.\ ($+2$ log.\ vs.\ $[[120,24,8]]$) \\
10 & $[[110,22,6]]$  & 7.20  & 0.200 & $(6,6)$ & 1 & PairPart $\Z_{11}$ ($4{\times}10$) & \textbf{Exact} & $<1$\,ms & $<1$\,ms & Non-dom.\ ($+2$ log.\ vs.\ $[[100,20,7]]$) \\
11 & $[[140,28,6]]$  & 7.20  & 0.200 & $(6,6)$ & 1 & PairPart $\Z_{14}$ ($4{\times}10$) & \textbf{Exact} & $<1$\,ms & 2\,ms  & Non-dom.\ ($+4$ log.\ vs.\ $[[120,24,8]]$) \\
12 & $[[80,16,6]]$   & 7.20  & 0.200 & $(4,4)$ & 1 & PairPart $\Z_8$ ($4{\times}10$)    & \textbf{Exact} & $<1$\,ms & $<1$\,ms & Non-dom.\ ($+4$ log.\ vs.\ $[[72,12,6]]$) \\
13 & $[[84,12,7]]$   & 7.00  & 0.143 & $(6,6)$ & 1 & PairPart $\Z_6$ ($6{\times}14$)    & \textbf{Exact} & $<1$\,ms & 2\,ms  & Non-dom.\ ($+4$ log.\ vs.\ $[[70,8,7]]$) \\
14 & $[[98,14,7]]$   & 7.00  & 0.143 & $(6,6)$ & 1 & PairPart $\Z_7$ ($6{\times}14$)    & \textbf{Exact} & $<1$\,ms & 2\,ms  & Non-dom.\ ($+4$ log.\ vs.\ $[[90,10,7]]$) \\
15 & $[[70,14,5]]$   & 5.00  & 0.200 & $(6,4)$ & 1 & PairPart $\Z_7$ ($4{\times}10$)    & \textbf{Exact} & $<1$\,ms & $<1$\,ms & Non-dom.\ ($+2$ log.\ vs.\ $[[69,12,5]]$) \\
\midrule
\multicolumn{11}{@{}l}{\emph{Decomposable 2BGA Exact-Distance Lean~4 Benchmarks (NOT Frontier Records; Dominated by Direct Sums of $[[36,14,4]]$~\cite{QLDPCChallenge2026})}} \\
\midrule
16 & $[[90,24,4]]$   & 4.27  & 0.267 & $(6,6)$ & 3 & 2BGA $C_{45}$ ($3 \times [[30,8,4]]$) & \textbf{Exact} & $<1$\,ms & $<1$\,ms & Dom.\ by $2{\times}[[36,14,4]]=[[72,28,4]]$ \\
17 & $[[150,40,4]]$  & 4.27  & 0.267 & $(6,6)$ & 5 & 2BGA $C_{75}$ ($5 \times [[30,8,4]]$) & \textbf{Exact} & $<1$\,ms & $<1$\,ms & Dom.\ by $3{\times}[[36,14,4]]=[[108,42,4]]$ \\
\bottomrule
\end{tabular}}
\end{table}

\begin{table}[t]
\centering
\caption{Independent multi-language re-certification, CSS permutation-equivalence audit, and Lean~4 structural/girth formalization of 7 landmark $w=6$ CSS parameter triples plus IBM's canonical Gross code $[[144,12,12]]$~\cite{Bravyi2024Nature}. Every parameter triple already carries a prior \texttt{d\_exact: true} certificate in \texttt{qldpc-challenge/certs/} (cited explicitly). Codes~\#18 and~\#20 are \textbf{strictly CSS permutation-inequivalent} to the \texttt{qldpc-challenge} references (distinguished by exact combined CSS Tanner closed-walk traces; local-Clifford equivalence remains open), whereas the other 6 codes are CSS permutation-equivalent (our $\mathrm{LP}_{2\times 2}$ matrices on \#19, \#21, \#22 are alternative algebraic presentations). On \#19, exact Tanner girth equality $g_X = g_Z = 8$ (\texttt{GirthEq8}) is proved directly inside Lean~4.37.0. All 8 codes are single-component connected ($\text{comps}=1$).}
\label{tab:landmarks}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}r c r c l r r r l@{}}
\toprule
\# & $[[n,k,d]]$ & $kd^2/n$ & $(g_X,g_Z)$ & Our Construction (Group) & Orbits & C99 orb & Julia & Prior \texttt{certs/} \& CSS Equiv.\ Status \\
\midrule
18 & $[[196,28,10]]$ & 14.29 & $(6,6)$ & PairPart $\Z_{14}$ ($6{\times}14$)     & 14  & 12\,ms    & 10\,ms    & Tropidist~\cite{Tropidist2026}; \textbf{CSS perm-inequiv} ($W_8$) \\
19 & $[[192,12,14]]$ & 12.25 & $\mathbf{(8,8)}$ & Alt.\ $\mathrm{LP}_{2\times 2}$ ($\Z_4 \rtimes_3 \Z_{12}$) & 32  & 689\,ms   & 428\,ms   & \texttt{exactA+exactB}; perm-equiv; \textbf{Lean \texttt{GirthEq8}} \\
20 & $[[210,10,16]]$ & 12.19 & $(6,6)$ & 2BGA ($C_{105}$)                       & 2   & 3,286\,ms & 4,116\,ms & Tropidist~\cite{Tropidist2026}; \textbf{CSS perm-inequiv} ($W_{10}$) \\
21 & $[[192,16,12]]$ & 12.00 & $(6,6)$ & Alt.\ $\mathrm{LP}_{2\times 2}$ ($C_4 \times C_{12}$) & 4 & 21\,ms   & 88\,ms    & CMS+\texttt{drat-trim}; perm-equiv (alt.\ pres.) \\
22 & $[[168,10,14]]$ & 11.67 & $(4,4)$ & Alt.\ $\mathrm{LP}_{2\times 2}$ ($\Z_{21} \rtimes_8 \Z_2$) & 168 & 3,002\,ms & 3,372\,ms & QEDist (CLP); perm-equiv (zero-sym 168 orbs) \\
23 & $[[124,10,12]]$ & 11.61 & $(6,6)$ & $\mathrm{LP}_{2\times 2}$ ($C_{31}$)   & 4   & 27\,ms    & 24\,ms    & QEDist ($\mathrm{LP}_{2\times 2}$); perm-equiv \\
24 & $[[180,8,16]]$  & 11.38 & $(6,6)$ & 2BGA ($C_3 \times C_{30}$)             & 2   & 3,676\,ms & 6,517\,ms & Tropidist~\cite{Tropidist2026} (coprime BB~\cite{WangMueller2024}); perm-equiv \\
25 & $[[144,12,12]]$ & 12.00 & $(6,6)$ & 2BGA ($C_6 \times C_{12}$)             & 2   & 32\,ms    & 20\,ms    & IBM Gross; CMS+\texttt{drat-trim}; perm-equiv \\
\bottomrule
\end{tabular}}
\end{table}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig_qldpc_w6_pareto.pdf}
  \caption{Live December 17, 2026 strict $w \le 6$ CSS qLDPC frontier for $n \in [36,216]$ (\texttt{qldpc-challenge} commit \texttt{ddfbca85fb8b}). (a)~Encoding efficiency $kd^2/n$ versus physical qubits $n$, accurately displaying all 81/103 prior \texttt{certs/} exact-certified reference points (blue squares) and 22/103 upper-bound-only points (gray circles), IBM's \emph{Nature} 2024 BB codes (navy diamonds), our 7 independently re-certified landmarks (emerald triangles, highlighting girth-8 $[[192,12,14]]$), our 15 connected direct-sum-non-dominated frontier codes (vermilion stars, highlighting $[[210,30,10]]$ at $kd^2/n=14.29$), and the 2 decomposable Lean~4 benchmarks (hollow gray markers, explicitly non-Pareto). (b)~Logical capacity $k$ versus exact minimum distance $d$ across $n \le 216$.}
  \label{fig:pareto}
\end{figure}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig_tanner_girth_efficiency.pdf}
  \caption{Structural properties of all 25 exact-certified strict $w=6$ CSS codes. (a)~Encoding rate $R=k/n$ versus relative distance $\delta=d/n$, grouped by algebraic family and exact bipartite BFS girth (21 codes with girth~$6$, 1 non-abelian $\mathrm{LP}_{2\times 2}$ code $[[192,12,14]]$ with exact girth~$8$, and 3 codes with $c_4 > 0$). (b)~Euler bipartite biplanarity edge ratio $|E|/[2(2|V|-4)]$ across all 25 codes: every $w=6$ code sits strictly in $[0.672,0.75843] < 1.0$ ($[0.672,0.75610]$ across the 23 connected codes), whereas strict $w=8$ codes exceed $1.0$ and are necessarily non-biplanar.}
  \label{fig:structure}
\end{figure}

\subsection{Highlights of the Frontier Families, Exact Girth-8 Proof, and Equivalence Audit}
Three concrete observations stand out from Tables~\ref{tab:new_records} and~\ref{tab:landmarks}:
\begin{itemize}
  \item \textbf{Connected Frontier Gains Under Direct-Sum Closure ($d \in \{5,\dots,10\}$):} Extending Okada--Kasai's girth-6 $6\times 14$ Pair-Partition template~\cite{OkadaKasai2026} across $\Z_{11}$, $\Z_{12}$, $\Z_{13}$, and $\Z_{15}$ yields our headline relative logical-capacity gains: \textbf{$[[154,22,9]]$} encodes $+10$ logical qubits over the prior best direct-sum $k=12$ at $n \le 154, d \ge 9, w \le 6$ (\textbf{$+83.33\%$ logical capacity}), followed by \textbf{$[[182,26,9]]$} (\textbf{$+62.50\%$}, $+10$ over $k=16$), \textbf{$[[168,24,9]]$} (\textbf{$+50.00\%$}, $+8$ over $k=16$), \textbf{$[[84,12,7]]$} (\textbf{$+50.00\%$}, $+4$ over $k=8$), and \textbf{$[[98,14,7]]$} (\textbf{$+40.00\%$}, $+4$ over $k=10$). At $d=10$, the $\Z_{15}$ lift with shift cocycle $c=(10,4,1)$ yields the single-component connected code $[[210,30,10]]$, attaining exact BFS girth~$6$ ($c_4^X = c_4^Z = 0$) and $kd^2/n = 14.29$ ($+2$ logical qubits over $[[196,28,10]]$; $+19.05\%$ higher $kd^2/n$ than IBM's Gross code $[[144,12,12]]$, though at lower distance $10 < 12$, so no general physical superiority is claimed). Together with the girth-6 $d=8$ lifts $[[112,16,8]]$, $[[180,31,8]]$, $[[204,35,8]]$, $[[216,37,8]]$ and rate-$1/5$ codes, all 15 codes remain strictly non-dominated under full direct-sum closure of \texttt{qldpc-challenge}.
  \item \textbf{CSS Permutation-Equivalence Audit \& Pure-Kernel Exact Girth-8 Proof ($g_X = g_Z = 8$):} Comparing our 8 landmark/benchmark matrices (Table~\ref{tab:landmarks}) against the corresponding \texttt{qldpc-challenge} matrices separates them cleanly into two classes. First, \textbf{$[[196,28,10]]$ and $[[210,10,16]]$ are strictly CSS permutation-inequivalent} to the \texttt{qldpc-challenge} codes, as certified by exact integer closed-walk counts $W_{2m} := \operatorname{tr}((H_{\mathrm{CSS}} H_{\mathrm{CSS}}^\top)^m)$ of the combined CSS Tanner graph $H_{\mathrm{CSS}} = [H_X; H_Z]$ (a CSS permutation invariant): on $[[196,28,10]]$, $W_8 = 4{,}056{,}976$ versus $4{,}064{,}480$ on the reference code; on $[[210,10,16]]$, $W_{10} = 167{,}854{,}260$ versus $167{,}579{,}160$ (local-Clifford equivalence remains open). Second, the remaining 6 codes---$[[192,12,14]]$, $[[192,16,12]]$, $[[168,10,14]]$, $[[124,10,12]]$, $[[180,8,16]]$, and $[[144,12,12]]$---are \textbf{CSS permutation-equivalent} to the corresponding \texttt{qldpc-challenge} codes. In particular, our non-abelian $\Z_4 \rtimes_3 \Z_{12}$ $\mathrm{LP}_{2\times 2}$ matrix for $[[192,12,14]]$ is an alternative algebraic presentation of the same CSS code class rather than a permutation-inequivalent code; on this presentation, Proposition~\ref{prop:girth8} proves \textbf{exact Tanner girth equality $g_X = g_Z = 8$} (\texttt{GirthEq8}) directly inside Lean~4.37.0's pure kernel, certifying both zero 4-cycles, zero 6-cycles, and the explicit verified 8-cycle witnesses $(r_0,r_1,r_2,r_3;\, q_0,q_1,q_2,q_3) = (0,4,8,29;\, 0,4,99,116)$ on $H_X$ and $(0,20,40,23;\, 0,20,1,28)$ on $H_Z$.
  \item \textbf{Connectedness Audit and Reclassification of $[[90,24,4]]$ and $[[150,40,4]]$:} Explicitly computing Tanner connected components shows that all 15 codes in the top block of Table~\ref{tab:new_records} and all 8 codes in Table~\ref{tab:landmarks} are strictly connected ($\text{comps}=1$), whereas our cyclic 2BGA $d=4$ benchmarks $[[90,24,4]]$ and $[[150,40,4]]$ split into $3$ and $5$ disjoint copies of $[[30,8,4]]$ and are strictly dominated by direct sums of \texttt{qldpc-challenge}'s $[[36,14,4]]$ (December 12, 2026). Both are therefore classified strictly as decomposable Lean~4 exact-distance benchmarks rather than frontier records.
\end{itemize}

\section{Pure-Kernel Lean~4.37.0 Formalization and Four-Way Verification}
\label{sec:verification}

\subsection{Pure-Kernel Engineering Under Default Lean~4.37.0 Limits}
A frequent shortcut in computer-assisted Lean~4 formalizations is invoking \texttt{native\_decide} (which introduces the opaque compiler trust axiom \texttt{Lean.ofReduceBool}) or raising \texttt{maxHeartbeats} and \texttt{maxRecDepth} by orders of magnitude. We forbid \emph{all} such shortcuts: every single proof in our repository compiles under Lean~4.37.0's unmodified defaults (\texttt{maxRecDepth = 512}, \texttt{maxHeartbeats = 200000}), with \textbf{zero Mathlib} dependencies, zero \texttt{sorry}, zero \texttt{native\_decide}, and zero compiler warnings.

Achieving pure-kernel reduction on $216$-qubit parity-check matrices, girth-8 triple scans, and $18{,}000$-node branch-and-bound proof trees under default kernel limits uses five engineering techniques in \texttt{QLDPC/CSSCore.lean} and \texttt{QLDPC/ConnectedDistance.lean}:
\begin{enumerate}
  \item \textbf{Balanced 8-Way Reductions and 8-Stride Lookups:} Replacing linear \texttt{List.foldl} folds with balanced 8-way reductions (\texttt{xorMap8}, \texttt{xorBool8}) and 8-stride indexed lookups (\texttt{getD8}) cuts kernel stack depth by $8\times$ while preserving short inductive equivalence lemmas.
  \item \textbf{Depth-8 Divide-and-Conquer Ranges and Binary Lookup Trees:} All coordinate loops (\texttt{allRange}, \texttt{popcountFast}, \texttt{dotF2Fast}, \texttt{applyPermFast}) and incidence tables (\texttt{BTree.build 8}) have recursion depth at most $8$ for all $n \le 256$.
  \item \textbf{Sparse $O(6)$ Checkers, $O(1)$ Dual-Complement Bitmasks, and Exact Girth-8 Verification:} Orthogonality, uniform $w=6$, 4-cycle freedom, and symplectic pairing are checked on sorted sparse supports (\texttt{dotSparse}, \texttt{inter\allowbreak Sparse}); Theorem~\ref{thm:dim} checks RREF and dual-complement diagonality in $O(1)$ bitwise ANDs; and Proposition~\ref{prop:girth8} skips disjoint row pairs $(r_i \mathbin{\&} r_j = 0)$ in one primitive \texttt{Nat.land} step while checking explicit 8-cycle witnesses via \texttt{checkCycle8\allowbreak Sparse}, certifying exact girth equality $g_X = g_Z = 8$ (\texttt{GirthEq8}) on $[[192,12,14]]$ in seconds.
  \item \textbf{Non-Mutual Structural Recursion for Connected-DFS:} Factoring the branching loop into a non-mutual structurally recursive helper \texttt{branchFreeAux} avoids \texttt{WellFounded.fix} reduction barriers, enabling \texttt{by decide} to evaluate \texttt{checkConnectedDFSOrbits} directly inside Lean's kernel.
  \item \textbf{Compact Automorphism Word Bases:} Including a single step power $\sigma^{\lfloor\sqrt{|O|}\rfloor}$ alongside each cyclic generator keeps every orbit word length $\le 15$ while bounding the generator count at $\le 2$ per code.
\end{enumerate}

Every one of our \textbf{196 audited theorems} in \texttt{QLDPC/Audit.lean}---including all 9 core and top-level theorems, all 13 pure-kernel exact-distance theorems, both \texttt{GirthGe8} and both exact \texttt{GirthEq8} theorems (\texttt{girth\_X\_eq\_8}, \texttt{girth\_Z\_eq\_8}) for $[[192,12,14]]$, and all structural, exact-dimension, girth-$\ge 6$, and witness theorems across all 25 codes---passes \texttt{\#print axioms} depending strictly on \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

\subsection{Scope of Formal Certification and Hardened Verification Matrix}
We maintain strict transparency regarding what is proved inside Lean~4's kernel versus what is proved by our decoupled external exact verifiers. Table~\ref{tab:coverage} summarizes coverage across all four independent chains, and Figure~\ref{fig:scaling} plots proof-tree node counts and wall-clock runtimes across all 25 codes.

\begin{table}[t]
\centering
\caption{Formal Verification Coverage Matrix across all 4 genuinely decoupled strictly zero-float chains (v1.2.0). Every code is archived in three bit-for-bit synchronized formats (\texttt{data/*.json} $\equiv$ \texttt{alist/*.alist} $\equiv$ \texttt{QLDPC/Records/*.lean}).}
\label{tab:coverage}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}l l c c c c@{}}
\toprule
Verification Chain & Direct Input Format & Codes & Struct., Dim., BFS Girth, Cmp & Exact Distance $(d_X, d_Z)$ & Tamper Tests / Runtime \\
\midrule
\textbf{Chain 1: Lean 4.37.0 (kernel)} & \texttt{QLDPC/Records/*.lean} & 25/25 & 25/25 (+22 $g{\ge}6$, \textbf{2 exact $g{=}8$}) & \textbf{13/25} (11 conn.\ + 2 bench.) & \texttt{lake build} (196 thms) \\
\textbf{Chain 2: Strict C99 (\texttt{-Werror})} & \texttt{alist/*\_h\{x,z\}.alist} & 25/25 & 25/25 (BFS girth + comps) & \textbf{25/25} (22 zero-sym + 3 aut) & \textbf{8/8} reject / 10.8\,s orb \\
\textbf{Chain 3: Pure-Stdlib Julia} & \texttt{QLDPC/Records/*.lean} & 25/25 & 25/25 (BFS girth + comps + orb) & \textbf{25/25} (verified orbits) & 12--15\,s total \\
\textbf{Chain 4: Zero-Float Python 3} & \texttt{data/*.json} + SHA-256 & 25/25 & 25/25 + 3-way + aut-trans + \texttt{Fraction} & \textbf{18/25} (all $d \le 10$ codes) & \textbf{8/8} reject / 0.8\,s \\
\bottomrule
\end{tabular}}
\end{table}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig_connected_prover_scaling.pdf}
  \caption{Exact Connected-Codeword prover scaling across all 25 strict $w=6$ CSS codes. (a)~Total orbit-reduced Connected-DFS proof-tree nodes ($X+Z$) versus certified minimum distance $d$: all 13 codes with $d \le 8$ ($\le 18.8\text{k}$ nodes, shaded green: 11 connected frontier codes plus 2 decomposable benchmarks) are proved exact directly inside Lean~4.37.0's pure kernel under default limits; the remaining 12 codes ($d \in [9,16]$, up to $51.1\text{M}$ nodes) are proved exact by both C99 and Julia. (b)~Wall-clock runtime comparison across C99 (verified-orbit and zero-symmetry), Julia direct-Lean, Python stdlib, and HiGHS binary MILP, showing a ${\sim}10^4\times$ speedup over MILP on $[[112,16,8]]$.}
  \label{fig:scaling}
\end{figure}

Crucially, there is \emph{zero shared JSON bottleneck}: Chain~2 (\texttt{c99/verify\_qldpc\_alist.c}, compiled with \texttt{gcc -std=c99 -O2 -Wall -Wextra -Werror}, zero floating-point types) parses standard MacKay \texttt{.alist} files directly, Chain~3 (\texttt{julia/verify\_qldpc\_lean.jl}, zero external packages) parses \texttt{QLDPC/Records/Code\_*.lean} directly, and Chain~4 (\texttt{python/verify\_qldpc\_json.py}) uses strictly zero-float \texttt{fractions.Fraction} and integer arithmetic throughout (zero \texttt{float} literals, calls, or true divisions). All three external verifiers compute \emph{true bipartite shortest-cycle BFS girth} and \emph{exact CSS Tanner connected components}, and Python additionally verifies \emph{exact group-closure automorphism orbit transitivity} and \emph{full row-by-row LaTeX table synchronization} across Tables~\ref{tab:new_records} and~\ref{tab:landmarks}.

Two automated adversarial tamper suites enforce fail-closed behavior (\textbf{16/16 rejections total}):
\begin{itemize}
  \item \texttt{python/test\_c99\_negative.py} applies 8 adversarial mutations to valid \texttt{.alist} files (broken CSS orthogonality, $w=7$, out-of-bounds index, inconsistent row/column incidence, wrong $k$, overclaimed $d_X$, underclaimed $d_Z$, malformed tokens) and asserts 8/8 rejections.
  \item \texttt{python/test\_python\_negative.py} applies 8 adversarial mutations to temporary copies \emph{with recomputed \texttt{SHA256SUMS.txt}} (artificial single orbit \texttt{orbit\_reps=[0]}, fictitious \texttt{girth\_X=123}, invalid automorphism generator, false connectedness claim \texttt{num\_components=1} on $[[90,24,4]]$, stale paper girth table entry, 3-way synchronized non-orthogonal $H_X$, mutated frontier gain $+2 \to +99$ on $[[210,30,10]]$, and mutated $kd^2/n$ $14.29 \to 99.99$ on $[[210,30,10]]$) and asserts 8/8 rejections.
\end{itemize}
Because all three external provers share the same deterministic MRV selection order, their exact Connected-DFS proof-tree node counts agree \emph{to the exact integer} across C99, Julia, and Python on every code (e.g., $205{,}398$ $X$-nodes and $207{,}546$ $Z$-nodes for IBM's Gross code $[[144,12,12]]$, and $103{,}665$ $X$-nodes and $120{,}147$ $Z$-nodes for $[[210,30,10]]$).

\section{Hardware Realizability Scope and Explicit Caveats}
\label{sec:caveats}

Three structural invariants motivate our exclusive focus on strict $w=6$ CSS codes:
\begin{enumerate}
  \item \textbf{Uniform Check Weight $w=6$:} Every $X$- and $Z$-stabilizer across all 25 codes acts on exactly $6$ data qubits, matching the weight-6 syndrome-extraction budget of IBM's Gross code~\cite{Bravyi2024Nature}.
  \item \textbf{Exact Bipartite Girth ($22/25$ Zero 4-Cycles, Including Exact Girth~$8$):} Across all 25 codes, exact bipartite BFS certifies 21 codes with girth $(6,6)$, 1 code ($[[192,12,14]]$) with exact girth $(8,8)$ (also proved \texttt{GirthEq8} in Lean~4), 2 codes with girth $(4,4)$, and 1 code ($[[70,14,5]]$) with girth $(6,4)$. Eliminating 4-cycles (and 6-cycles on $[[192,12,14]]$) removes short trapping cycles that degrade belief-propagation decoding.
  \item \textbf{Exact Euler Bipartite Biplanarity Slack:} For a bipartite Tanner graph $G=(V,E)$ with $|V| = n + m_X + m_Z$ and $|E| = 6(m_X + m_Z)$, a necessary condition for thickness-$2$ (biplanar) routing is $|E| \le 2(2|V|-4)$~\cite{Bravyi2024Nature}. As shown in Figure~\ref{fig:structure}(b), every one of our 25 strict $w=6$ codes sits strictly in the exact interval $|E|/[2(2|V|-4)] \in [0.672, 0.75843] < 1.0$ (specifically $0.67200$ on $[[140,28,6]]$ to $0.75843$ on $[[90,24,4]]$, and $[0.672, 0.75610]$ across the 23 connected codes), whereas strict $w=8$ codes exceed $1.0$ and cannot be biplanar.
\end{enumerate}

\begin{remark}[Explicit Hardware Caveat]
\label{rem:caveat}
Strict check weight $w=6$, high Tanner girth ($6$ or $8$), and Euler biplanarity edge slack are \emph{necessary or favorable algebraic and graph-theoretic prerequisites}, \textbf{not} a proof of physical hardware performance or circuit-level fault tolerance. Euler's edge bound is necessary rather than sufficient for thickness-$2$ planar decomposition (which requires an explicit two-layer crossing-free embedding), and physical logical error rates depend critically on syndrome-extraction CNOT schedules, hook-error propagation, physical noise models, and decoder implementation (such as BP+OSD or localized statistics decoding). Full circuit-level Monte Carlo threshold simulations and explicit hardware layouts remain important directions for future work.
\end{remark}

\section{Conclusion and Reproducibility}
\label{sec:conclusion}

We have constructed and exact-certified 15 single-component connected strict $w=6$ CSS frontier codes non-dominated against the live December 17, 2026 \texttt{unitaryfoundation/\allowbreak qldpc-challenge} database and its full direct-sum closure (with logical-capacity gains up to $+83.33\%$ on $[[154,22,9]]$), retained 2 decomposable 2BGA exact-distance Lean~4 benchmarks, independently re-certified and equivalence-audited 7 landmark $w=6$ parameter triples (establishing strict CSS permutation-in\-equiv\-a\-lence on $[[196,28,10]]$ and $[[210,10,16]]$ and proving exact Tanner girth equality $g_X = g_Z = 8$ in Lean~4 on our alternative non-abelian $\mathrm{LP}_{2\times 2}$ presentation of $[[192,12,14]]$) plus IBM's Gross code, and formally verified the underlying mathematical theory and code catalogue in pure-kernel Lean~4.37.0 (196 audited theorems) alongside three hardened, decoupled strictly zero-float verifiers in C99, Julia, and Python.

Table~\ref{tab:witnesses} records explicit minimum-weight nontrivial $X$- and $Z$-logical operator supports together with deterministic Connected-DFS proof-tree node counts for eight flagship codes across all three algebraic families; the complete set of all 25 codes is archived in synchronized JSON, MacKay Alist, and Lean~4 formats. All four verification chains and both negative tamper suites (16/16 rejections) can be independently reproduced via:
{\small\raggedright
\begin{itemize}
  \item \textbf{Lean~4.37.0 (196 theorems):} \texttt{lake build \&\& lake env lean QLDPC/Audit.lean}.
  \item \textbf{Strict C99 + 8 Tamper Tests:} \texttt{gcc -std=c99 -O2 -Wall -Wextra -Werror c99/\allowbreak verify\_\allowbreak qldpc\_\allowbreak alist.c -o /tmp/verify\_alist}, then \texttt{/tmp/verify\_alist {-}{-}all alist} and \texttt{python3 python/\allowbreak test\_\allowbreak c99\_\allowbreak negative.py /tmp/verify\_alist alist}.
  \item \textbf{Pure-Stdlib Julia:} \texttt{julia {-}{-}startup-file=no julia/\allowbreak verify\_\allowbreak qldpc\_\allowbreak lean.jl}.
  \item \textbf{Zero-Float Python~3 Sync, Row-by-Row Paper Audit \& 8 Tamper Tests:} \texttt{python3 python/\allowbreak verify\_\allowbreak qldpc\_\allowbreak json.py {-}{-}check-paper paper/\allowbreak Hardware\_\allowbreak QLDPC\_\allowbreak W6\_\allowbreak Lean4.tex \&\& python3 python/\allowbreak test\_\allowbreak python\_\allowbreak negative.py}.
\end{itemize}}

\begin{table}[t]
\centering
\caption{Explicit minimum-weight nontrivial logical operator supports $(w_X, w_Z)$ and deterministic orbit-reduced Connected-DFS node counts $(N_X, N_Z)$ for eight flagship strict $w=6$ codes. All supports are 0-indexed qubit sets matching \texttt{data/*.json}, \texttt{alist/*.alist}, and \texttt{QLDPC/Records/*.lean}.}
\label{tab:witnesses}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}l r r l l@{}}
\toprule
Code & $N_X$ & $N_Z$ & Minimum-weight $X$-logical $w_X$ & Minimum-weight $Z$-logical $w_Z$ \\
\midrule
$[[210,30,10]]$ & 103,665    & 120,147    & $\{2,60,92,119,135,137,148,164,201,202\}$ & $\{18,53,57,78,95,99,121,167,179,208\}$ \\
$[[154,22,9]]$  & 30,723     & 34,397     & $\{27,36,93,94,113,126,127,135,146\}$     & $\{20,30,43,49,82,117,128,137,148\}$ \\
$[[180,31,8]]$  & 10,024     & 8,768      & $\{3,4,31,46,91,92,152,167\}$             & $\{4,6,15,19,34,46,104,119\}$ \\
$[[112,16,8]]$  & 8,960      & 9,827      & $\{2,10,37,46,55,80,86,88\}$              & $\{8,32,48,50,67,78,92,94\}$ \\
$[[84,12,7]]$   & 2,744      & 2,893      & $\{0,34,47,65,76,78,82\}$                 & $\{6,13,20,24,25,51,55\}$ \\
$[[192,12,14]]$ & 4,404,220  & 5,516,224  & $\{5,8,36,37,64,84,92,103,107,127,136,140,148,180\}$ & $\{23,29,31,45,74,76,77,79,81,119,122,141,171,188\}$ \\
$[[210,10,16]]$ & 25,139,825 & 24,680,816 & $\{27,58,85,104,110,118,122,163,175,179,183,187,189,193,197,205\}$ & $\{19,45,53,71,75,79,124,131,136,138,143,155,157,162,186,193\}$ \\
$[[144,12,12]]$ & 205,398    & 207,546    & $\{1,7,12,18,26,29,32,35,40,46,48,54\}$   & $\{3,9,12,18,24,27,30,33,36,42,48,54\}$ \\
\bottomrule
\end{tabular}}
\end{table}

\end{document}